\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{microtype,etoolbox}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Weak units and connected homotopy 3-types},pdfauthor={Zhenyu Sun}}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\Gr}{\mathcal H}
\newcommand{\Sg}{\mathcal S}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\nf}{\operatorname{nf}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\sm}{\mathbin{\star}}
\newcommand{\se}{\mathbin{;}}
\newcommand{\tens}{\mathbin{\otimes}}
\newcommand{\Bcl}{\mathrm B}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\Ob}{\operatorname{Ob}}
\newcommand{\iso}{\cong}
\title{Weak units and connected homotopy 3-types}
\author{Zhenyu Sun}
\date{}
\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
Every pointed path-connected homotopy 3-type admits a one-object model with strictly associative composition, strict interchange and a weak unit. Its hom 2-category is a strict 2-groupoid and the multiplication of the weak unit is an isomorphism. We construct the model from a Gray-groupoid by allowing planar boxes and their formal inverses. Exchanges and cancellations have coherent normal forms and a sharp bound of~$N(N-1)/2$ steps for~$N$ events. Evaluation on geometric nerves is a split trivial Kan fibration. Its section is natural for strict Gray-functors.

We recover both Postnikov cocycles by comparing composites of triangles and tetrahedra. The self-braiding determines the restriction of the second class to the universal cover. A mixed class with sign coefficients vanishes on both the cover and a chosen section over the fundamental group, yet distinguishes two connected 3-types.
\end{abstract}

\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.36em}{}{}
\makeatother
\small\linespread{0.94}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{The realization problem}

A weak unit can carry a braiding even when interchange is strict. Joyal and Kock used this observation to model simply connected homotopy 3-types~\cite{JK}. For a connected space there is a further question. How much of the homotopy type can be recovered from the endomorphisms of the unit, and where is the rest of the information stored?

Write~$G,A,B$ for the first three homotopy groups. The unit endomorphisms see a quadratic map from~$A$ to~$B$. The whole space also has actions of~$G$ on~$A$ and~$B$ and classes in
\[
 H^3(G;A)\qquad\text{and}\qquad H^4(P_2X;B),
\]
where coefficients carry their given actions. The group in degree four is computed on a two-stage whose simplices have labels on triangles as well as on edges. Even a class vanishing on the universal cover can depend essentially on those triangles.

\paragraph{The model.}
A strict 2-groupoid is a strict 2-category in which arrows and 2-arrows have strict inverses for their respective compositions. A semimonoidal structure here is a strictly associative strict 2-functor~$M\colon\C\times\C\to\C$ on the cartesian product, written~$\tens$. A weak unit~$(I,m)$ consists of an object~$I$ for which both tensor translations are biequivalences and an equivalence~$m\colon I\tens I\to I$~\cite[\S1]{JK}. We supply the corresponding unit constraints explicitly. Write~$\Sigma\C$ for the one-object tricategory with hom~$\C$, and~$N$ for the geometric nerve in Section~\ref{nerve-section}. We use~$\Bcl_3=|N(-)|$ as a classifying space model~\cite[Theorem~5.4]{CH}, pointed at the unique vertex.

\begin{theorem}\label{main}
Let~$X$ be a pointed path-connected homotopy 3-type. There exist a semimonoidal strict 2-groupoid~$\C$ and a weak unit~$(I,m)$ such that~$m$ is an isomorphism, each object has a tensor inverse up to isomorphism and
\[
                         \Bcl_3\Sigma\C\simeq X
\]
by pointed weak equivalences. More precisely, for a reduced Kan model~$K$ of~$X$ and the one-object Gray-groupoid~$\Gr=\Pi_3K$ there is a span
\begin{equation}\label{span}
 K\xrightarrow{\ \eta\ }N\Gr\xleftarrow{\ p\ }N\Sigma\C .
\end{equation}
Here~$\eta$ is a weak equivalence and~$p$ is a trivial Kan fibration. Its section~$s$ exhibits~$N\Gr$ as a simplicial strong deformation retract. The assignment~$\Gr\mapsto\C$ and the section~$s$ are functorial for strict Gray-functors.
\end{theorem}

The two strict inverses in the hom do not make the object unit strict. The words~$I$ and~$II$ have different lengths. This distinction allows a strict equality of two diagrams to encode a nonidentity crossing after evaluation. A second distinction is equally important. A box with inverse label need not be the formal inverse of the original box. Only the latter is subject to cancellation.

\paragraph{The results in context.}
Simpson exhibited the obstruction to modelling all 3-types by strict 3-groupoids~\cite{Sim}. The Gray-groupoid approach of Berger and Lack~\cite{Ber,Lack} retains a weak interchange law. Cegarra and Heredia realize connected 3-types by bicategorical groups~\cite[Proposition~5.12]{CH}. In the other direction, weak object units and strict composition can be obtained for general tricategories using positive diagrams~\cite{Sun}. That construction gives a realization by fair 3-groupoids with equivalences in the homs. A positive history of nonzero length cannot have a strict stacking inverse, since exchanges preserve length.

We impose inverse relations and prove that all resulting comparisons are coherent. Theorem~\ref{nf} gives the exact worst-case number of steps, including cancellations. Proposition~\ref{fib} proves the stronger lifting property in~\eqref{span} directly on simplices. Section~\ref{post-sec} constructs a twisted cochain model inside the geometric nerve, and Theorem~\ref{trace} identifies the part of the second invariant detected by the crossing. These are representation and comparison results. An equivalence of localizations for groupoids and truncated spaces as in~\cite[Conjecture~1]{Sim} would also require a comparison of morphisms beyond the strict maps considered here.

\section{Gray-groupoids and the input space}\label{gray}

We use the usual Kan model structure on simplicial sets~\cite[Chapter~I]{GJ}. A reduced Kan complex has a single vertex. For a pointed path-connected space take the full simplicial subset of its singular complex on the base vertex. Horns of dimension at least two prescribe all vertices, and the constant edge fills either one-dimensional horn. This subcomplex has the same based homotopy groups, since the simplices and homotopies defining them use only the base vertex. The inclusion is therefore a weak equivalence. In particular the pointed comparisons include the usual evaluation from the realization of the singular complex.

For the Gray-groupoid adjunction~$\Pi_3\dashv N$, the unit~$\eta\colon K\to N\Pi_3K$ is a weak equivalence for a 3-type, and the nerve of a Gray-groupoid is Kan. We use the composition convention in the proof of~\cite[Proposition~5.2]{Lack} and the unit criterion following Proposition~5.3 there, based on~\cite[Proposition~3.2]{Ber}. In particular~$\Ob(\Pi_3K)=K_0$ canonically. Indeed, maps to the indiscrete groupoid on a set~$S$, regarded as a Gray-groupoid, are arbitrary object functions. Its nerve is the 0-coskeleton of~$S$, so the assertion follows by adjunction. If the input consists of Postnikov data, one can instead take the reduced twisted complex~\eqref{post} below as~$K$.

\paragraph{Conventions.}
From now on~$\Gr$ is any one-object Gray-groupoid. Let~$H$ be its group of 1-cells, with unit~$1$, and~$\D=\Gr(*,*)$ its strict hom 2-groupoid. Products~$fg$ and stacks~$a\se b$ of 2-cells are in execution order. Top cells compose as~$v\circ u$, with~$u$ first. Write~$\sm$ for their composition along~$\se$ in~$\D$. The symbol~$1$ also denotes identities in the dimension determined by the context.

In the left-first cubical presentation the normal pseudofunctor
\[
 P_0\colon\D\times\D\longrightarrow\D
\]
takes~$(a\colon f\Rightarrow f',b\colon g\Rightarrow g')$ to~$(ag)\se(f'b)$. Its compositor
\begin{equation}\label{swap}
 \chi_{a,b;c,d}\colon P_0(a,b)\se P_0(c,d)\Longrightarrow P_0(a\se c,b\se d)
\end{equation}
moves the later left event~$c$ before the earlier right event~$b$. It is an identity if either of these two events is an identity. Whiskering by a 1-cell is strict.

We record how comparisons of longer lists work. The iterated compositor of a pseudofunctor is independent of bracketing. In the product, two successive arrows acting in distinct coordinates commute. Grouping them first shows that their comparison in decreasing coordinate order is the comparison in increasing order preceded by the interchanger. In two coordinates this proves that a crossing of two strings expands into the consecutive crossings of their events, by strictness in each variable.

In three coordinates the two bracketings of~$P_0$ agree on the coordinate cells and their interchangers by enriched associativity. On two successive rows~$(a,b,c)$ and~$(d,e,f)$, expansion first moves~$d$ past~$c$. The remaining moves, of~$d$ past~$b$ and of~$e$ past~$c$, have disjoint time intervals and commute. This proves equality on compositors too. For three events in reverse spatial order, both ways of sorting them now give the iterated comparison to the ordered product. We shall use this braid relation with arbitrary fixed intervening wires.

\section{Signed planar histories}\label{signed}

The objects of~$\C$ are nonempty words in~$H$. Write~$|u|$ for the product of a word~$u$ and~$\ell(u)$ for its length. The product of words is juxtaposition. For every pair of words~$u,v$ and 2-cell~$a\colon |u|\Rightarrow |v|$ introduce a positive box
\[
                         [u,v;a]\colon u\longrightarrow v
\]
and a distinct formal inverse with reversed boundary and label~$a^{-1}$. A bar denotes the involution on signed boxes. In particular~$\overline{[u,v;a]}$ and~$[v,u;a^{-1}]$ are different generators. An identity label still gives a box.

A \emph{history} consists of a starting word and a list of events. An event~$b_i$ replaces the input of a signed box~$b$ by its output at offset~$i$, the number of letters to its left. Let~$m_b,n_b$ be the input and output lengths and put~$\Delta_b=n_b-m_b$. Every intervening word is called a frontier. Evaluate an event in~$\D$ by whiskering its label on both sides by the products of the exterior words. The evaluation~$\ev(w)$ of a history~$w$ is the stack of these cells.

\subsection{Exchanges and cancellations}

The two forward rules apply in every context.
\begin{align}
 a_i b_j &\longrightarrow b_j a_{i+\Delta_b}
                &&\text{if }j+m_b\le i, \tag{S}\label{S}\\
 a_i\bar a_i &\longrightarrow \varnothing . &&\tag{C}\label{C}
\end{align}
In~\eqref{S} the input of~$b$ is wholly to the left of the output of~$a$. It was already available before~$a$, and replacing it first shifts~$a$ by~$\Delta_b$. The comparison of evaluations is~\eqref{swap} in the given context. Rule~\eqref{C} deletes just the indicated pair. Its comparison is an identity by strict invertibility in~$\D$. A diagram is a history modulo the two rules and their reverses.

\begin{theorem}[Signed normalization]\label{nf}
Every diagram has a unique irreducible history. All zigzags of moves between two fixed histories induce the same invertible 3-cell between their evaluations. For an initial history of~$N$ events, a forward reduction using~$d$ cancellations has at most
\begin{equation}\label{bound}
                       \binom N2-d
\end{equation}
exchanges. For every~$0\le d\le\lfloor N/2\rfloor$ there is a complete reduction attaining this bound.
\end{theorem}

\begin{proof}
Give the occurrences distinct names for counting purposes. We first show that in any finite forward path we can follow each surviving occurrence with a fixed interval of support. A difficulty with assigning intervals at the start is that splitting a merged wire into equal pieces need not restore the original cuts.

Instead start at the \emph{last history of the path}. Give its initial wires consecutive intervals of positive length. At each event repartition the union of the input intervals into the required number of positive output intervals, keeping the exterior cuts. The common union is the support of this occurrence. Now carry the decoration backwards through the path. Undoing an exchange presents no difficulty, since the two repartitions have disjoint interiors. Undoing a cancellation inserts a box and its inverse at one frontier. Choose the intermediate cuts arbitrarily inside the block and restore the original cuts exactly at the second event. This preserves all later decorations. Thus along the whole path a named event keeps its interval until it disappears, and the two events deleted together have identical supports.

An exchange puts two intervals with disjoint interiors into strictly increasing midpoint order. The relative time order of two surviving names can change only by their mutual exchange. They can therefore exchange at most once. A pair deleted together cannot previously have exchanged. Charging each step, including each deletion, to its unordered pair of names proves~\eqref{bound}. The argument applies to every finite prefix, so infinite reductions are impossible.

For sharpness use~$N-d$ wires. Put a unary inverse pair on each of~$d$ wires and a single unary event on every remaining wire. Execute these blocks from right to left. Sort all distinct wires before making any deletions. Every pair from different wires exchanges once, giving~$\binom N2-d$ exchanges, followed by~$d$ cancellations. For~$N=0$ use the empty history on one wire.

We next check all local branchings, retaining the comparisons of evaluations. Two steps in disjoint time intervals commute because either step leaves the terminal frontier of its interval unchanged. Their 3-cells commute by strict interchange in~$\D$.

For two overlapping exchanges~$a_i b_j c_k$, the three blocks are disjoint and ordered from right to left. The routes with successive exchange positions~$1,2,1$ and~$2,1,2$ both give
\[
                         c_k b_{j+\Delta_c} a_{i+\Delta_b+\Delta_c}.
\]
The comparisons agree by the braid relation of Section~\ref{gray}. For two overlapping cancellations~$a_i\bar a_i a_i$ either deletion leaves the same signed event, with identity comparison. The temporary names play no role in equality of histories.

Each mixed branching has one of the following longer routes.
\begin{align*}
 a_i\bar a_i b_j
 &\longrightarrow a_i b_j\bar a_{i+\Delta_b}
 \longrightarrow b_j a_{i+\Delta_b}\bar a_{i+\Delta_b}
 \longrightarrow b_j,\\
 b_j a_i\bar a_i
 &\longrightarrow a_i b_{j+\Delta_a}\bar a_i
 \longrightarrow a_i\bar a_i b_j
 \longrightarrow b_j .
\end{align*}
The first uses~$j+m_b\le i$. The second uses~$i+m_a\le j$, equivalently~$i+n_a\le j+\Delta_a$. In either case the other route deletes the pair at once. The two successive swaps expand the crossing of a string with the disjoint event. The string evaluates to a label followed by its strict inverse, so that crossing is an identity. This accounts for the whiskers on both swaps. A single pair cannot admit both rules because its widths are positive.

Induct on the maximum remaining length of a reduction. In a branching, continue both first steps to the common history just constructed. By induction each successor has a unique normal endpoint and comparison to it. Commutativity of the branching gives the same conclusions at the original history. Write~$r_w$ for this comparison. For each step~$z\colon w\to w'$,
\[
                        r_w=r_{w'}\circ\ev(z).
\]
Consequently the normal endpoint is constant on each diagram and any zigzag from~$w$ to~$v$ has comparison~$r_v^{-1}\circ r_w$.
\end{proof}

The estimate counts elementary moves, with no bound on the width of intermediate frontiers. Delpeuch and Vicary study oriented exchanges and confluence for boundary-connected string diagrams, allowing more general arities~\cite[Theorems~3.4 and~4.2]{DelV}. In diagram groups the analogue of~\eqref{C} is dipole reduction~\cite[\S2]{Gen}. Here the list order and the 3-cell of comparison matter simultaneously. Ordinary Gray pasting coherence~\cite{DV} alone does not address the mixed branchings.

\subsection{Two operations on diagrams}

For a diagram~$A$ write~$\nf(A)$ for its normal history. Define~$Eu=|u|$ on words and~$EA=\ev(\nf(A))$. Stacking~$A\se B$ is concatenation. The empty histories~$1_u$ are strict identities. Reversing a list and replacing each event by its formal inverse at the same offset gives a strict two-sided inverse by successive deletions. It is independent of the representative by uniqueness of inverses.

Juxtaposition~$A\tens B$ executes the left history first and the right history second with their exterior contexts. Both operations respect the two relations and are strictly associative. Moving the middle two disjoint lists past each other gives
\begin{equation}\label{rect}
 (A\tens B)\se(C\tens D)=(A\se C)\tens(B\se D).
\end{equation}
Left-first juxtaposition of normal histories is normal. At the join the two events, when present, are on disjoint blocks in increasing order, precluding both rules. It follows that
\begin{equation}\label{exact}
                   E(A\tens B)=P_0(EA,EB),\qquad E1_u=1_{|u|}.
\end{equation}

For two composable diagrams put
\[
 c_{A,B}=r_{\nf(A)\nf(B)}\colon EA\se EB\Longrightarrow E(A\se B).
\]
This is the identity if either history is empty. The two orders of normalization in Theorem~\ref{nf} give the identities
\begin{align}
 c_{A\se B,C}\circ(c_{A,B}\sm1)
     &=c_{A,B\se C}\circ(1\sm c_{B,C}),\label{coc}\\
 c_{A\tens B,C\tens D}
     &=P_0(c_{A,C},c_{B,D})\circ\chi_{EA,EB;EC,ED}.\label{block}
\end{align}
For~\eqref{coc} normalize a triple in two stages. For~\eqref{block} start with four normal lists in row order. Move the whole~$C$ list through~$B$, which gives the indicated interchanger by string expansion. Normalize the two columns separately. Their left-first juxtaposition is normal by~\eqref{exact}. This proves~\eqref{block} even when both columns undergo cancellations. In particular~$A\se A^{-1}=1$ in the diagram groupoid, while the comparison with the identity for~$EA\se E(A^{-1})$ is supplied by~$c_{A,A^{-1}}$.

\section{The strict 2-groupoid and its weak unit}\label{unit-sec}

\subsection{Transport of top cells}

For parallel diagrams~$A,A'\colon u\to v$ define the 2-arrows of~$\C$ by
\begin{equation}\label{top}
             \C_2(A,A')=\Gr_3(EA,EA').
\end{equation}
Thus a 2-arrow has a fixed diagram boundary and a label. Evaluation is bijective for each such boundary. Top composition and identities are inherited from~$\D$. For~$z\colon A\Rightarrow A'$ and~$w\colon B\Rightarrow B'$ prescribe the other two operations by
\begin{equation}\label{transport}
 \begin{aligned}
 E(z\se w)&=c_{A',B'}\circ(Ez\sm Ew)\circ c_{A,B}^{-1},\\
 E(z\tens w)&=P_0(Ez,Ew),
 \end{aligned}
\end{equation}
whenever the boundaries match.

\begin{proposition}\label{semi}
These operations make~$\C$ a semimonoidal strict 2-groupoid. Evaluation with compositor~$c$ is a normal pseudofunctor~$E\colon\C\to\D$, a biequivalence, and satisfies
\begin{equation}\label{strong}
                         EM=P_0(E\times E)
\end{equation}
as pseudofunctors.
\end{proposition}

\begin{proof}
In a composite of stacked pairs the adjacent inverse comparisons in~\eqref{transport} cancel, so stacking preserves top composition and identities. Two bracketings of a triple stack conjugate the same label by the two sides of~\eqref{coc} at its ends. This proves strict associativity. Empty lists give strict identities. Arrows have the diagram inverses already constructed, and top cells are invertible in~$\D$. The first equation of~\eqref{transport} is exactly naturality of~$c$, whose remaining axioms follow from~\eqref{coc} and the empty lists.

For four top cells between a rectangle as in~\eqref{rect} and a primed rectangle, abbreviate their labels by~$u,v,w,z$. Naturality of the interchanger gives
\[
 \chi'\circ\bigl(P_0(u,v)\sm P_0(w,z)\bigr)\circ\chi^{-1}
               =P_0(u\sm w,v\sm z).
\]
Substituting~\eqref{block} at both ends of the first line of~\eqref{transport} therefore gives the label
\[
 P_0(c_{A',C'},c_{B',D'})\circ P_0(u\sm w,v\sm z)
                          \circ P_0(c_{A,C}^{-1},c_{B,D}^{-1}).
\]
This is precisely the label obtained by stacking the columns first. Their boundaries agree by~\eqref{rect}, so~\eqref{top} proves strict interchange. The action of~$P_0$ on hom categories preserves composition and identities. This proves strict 2-functoriality of~$M$. Its associativity follows from concatenation and the ternary calculation of Section~\ref{gray}. Equality~\eqref{strong} holds on cells by~\eqref{exact} and~\eqref{transport}, on units by normality, and on compositors by~\eqref{block}.

Each~$f\in H$ lifts to~$[f]$. For fixed~$u,v$, every~$a\colon |u|\Rightarrow |v|$ lifts to the positive box~$[u,v;a]$. Full faithfulness on each hom category is~\eqref{top}.
\end{proof}

\subsection{Unit constraints}

Take
\[
                 I=[1],\qquad m=[II,I;1_1].
\]
Its inverse is the formal negative of~$m$. Both tensor translations by~$I$ become~$E$ after evaluation by~\eqref{strong} and the Gray unit laws. They are biequivalences by two-out-of-three. For any~$u$ the word~$[|u|^{-1}]$ is a tensor inverse up to isomorphism, using the positive boxes labelled~$1_1$ from either product to~$I$.

To specify degeneracies in the nerve we choose the two unitor components
\begin{equation}\label{unitors}
 \lambda_u=[Iu,u;1_{|u|}],\qquad \rho_u=[uI,u;1_{|u|}].
\end{equation}
They agree at~$I$. The next observation keeps track of comparisons when cells with identity labels occur inside longer expressions.

\begin{lemma}\label{lift}
Let~$F,F'\colon\mathcal B\to\C$ be strict 2-functors such that~$EF=EF'$ as pseudofunctors. Choose arrows~$\theta_x\colon Fx\to F'x$ with~$E\theta_x=1$. They extend uniquely to a pseudonatural transformation whose postcomposition by~$E$ is the identity. Between two such lifts there is a unique modification with identity labels, and it is invertible.
\end{lemma}

\begin{proof}
For~$a\colon x\to y$ use the unique top cell
\begin{equation}\label{theta}
 \theta_a\colon Fa\se\theta_y\Longrightarrow\theta_x\se F'a,\qquad
 E\theta_a=c_{\theta_x,F'a}\circ c_{Fa,\theta_y}^{-1}.
\end{equation}
Indeed, postcomposition by~$E$ inserts~$c_{Fa,\theta_y}$ on entry and~$c_{\theta_x,F'a}^{-1}$ on exit. To check the axioms compare pastings after these changes of coordinates on the outside. An internal comparison cancels against its inverse by~\eqref{transport}. Rebracketing a triple makes no difference by~\eqref{coc}. For composable~$a,b$ the remaining equality is~$c_{Fa,Fb}=c_{F'a,F'b}$, the compositor part of~$EF=EF'$. For a 2-cell~$z$ it is~$EFz=EF'z$. The empty-list convention proves the unit axiom. The modification square for the identity-labelled components reduces in the same coordinates to the identity on~$EFa$. Bijectivity in~\eqref{top} proves the assertions.
\end{proof}

Apply the lemma to each translation and the identity. Call a diagram \emph{neutral} if it has a history all of whose box labels are identities. Stacks and tensors of neutral diagrams are neutral. Their normal histories still have only identity labels, since reduction only permutes and deletes events. Thus~$c_{A,B}$ is an identity for neutral~$A,B$. In particular the inverses of~\eqref{unitors} are neutral. Applying Lemma~\ref{lift} in the reverse direction gives inverse transformations. The composite components are strict identities, and postcomposing the composite transformations introduces only comparisons between neutral components. Uniqueness then gives identity composites, so the adjunction units and counits may be identities.

Take associativity and pentagon data to be identities. For words~$u,v$ use identity labels for the modifications
\begin{align*}
 K^\lambda_{u,v}&\colon\lambda_{uv}\Longrightarrow\lambda_u\tens1_v,\\
 K_{u,v}&\colon1_u\tens\lambda_v\Longrightarrow\rho_u\tens1_v,\\
 K^\rho_{u,v}&\colon1_u\tens\rho_v\Longrightarrow\rho_{uv}.
\end{align*}
For example the two transformations in the middle go from~$(u,v)\mapsto uIv$ to~$(u,v)\mapsto uv$. Their postcompositions are identities by~\eqref{strong}, since tensoring the transformations in~\eqref{theta} introduces only Gray comparisons with an identity argument. The same holds for the two outer pairs. Thus the modification squares follow from Lemma~\ref{lift}. With both unitors oriented towards the shorter word the two normalization laws of~\cite[\S6.2, (17)--(18)]{JKC} become
\begin{align*}
 K_{u,vw}&=(K_{u,v}\tens1_{1_w})\circ(1_{1_u}\tens K^\lambda_{v,w}),\\
 K_{uv,w}&=(K^\rho_{u,v}\tens1_{1_w})\circ(1_{1_u}\tens K_{v,w}).
\end{align*}
Both sides have identical boundaries and identity labels by neutrality. This supplies the tricategory~$\Sg=\Sigma\C$. The strict isomorphism~$m$ contracts two wires to one. Pseudonaturality is still necessary, since contracting before and after an arbitrary box can give different diagrams.

\section{Evaluation on geometric nerves}\label{nerve-section}

\subsection{The pentagon in comparison coordinates}

We use unitary geometric nerves~\cite[Definition~5.1 and Example~5.11]{CH}. In our execution order the composite of~$f$ followed by~$g$ is~$f\tens g$, so a convention writing the later factor on the left interchanges the names of the two unitors. We use the inverse unitor when its direction is reversed. We orient tetrahedral cells as in~\cite[proof of Proposition~5.2]{Lack}. This records the inverse of the cell in~\cite[p.~2006]{CH}. Inverting the cells reverses both pentagon paths and the prescribed degeneracies, giving canonically isomorphic nerves.

A simplex of~$N\Sg$ has the unique vertex, words~$p_{ij}$ on its edges, and diagrams and top cells
\begin{align*}
 A_{ijk}&\colon p_{ij}p_{jk}\longrightarrow p_{ik},\\
 \Gamma_{ijkl}&\colon
 (A_{ijk}\tens1_{p_{kl}})\se A_{ikl}
 \Longrightarrow
 (1_{p_{ij}}\tens A_{jkl})\se A_{ijl}
\end{align*}
on its triangles and tetrahedra, indexed in increasing order. Denote the two expressions in the last line by~$L,R$. The same description applies in~$N\Gr$ with words replaced by elements of~$H$ and diagrams by 2-cells. Faces are restriction.

On five vertices, compare the routes from the fully left-associated to the fully right-associated reduction of the four input edges. Omitting fixed contexts, the long route uses
\begin{equation}\label{routes}
 \Gamma_{0123},\ \Gamma_{0134},\ \Gamma_{1234}
 \qquad\text{and the short route uses}\qquad
 \Gamma_{0234},\ \chi^{-1},\ \Gamma_{0124}.
\end{equation}
Indeed, the short route first reduces the first pair and then the last pair, but the next tetrahedron requires the last pair to have been reduced first. The intervening move changes left-first to right-first, hence uses the inverse of~\eqref{swap}. In~$\Sg$ it is the identity by~\eqref{rect}. Equality of these pastings is the pentagon. There are no higher labels or conditions, so both nerves are 4-coskeletal.

On edges define~$p$ by taking products and on triangles by evaluation. For each expression~$w$ in triangles and identities write~$w_{\Sg}$ for its diagram and~$w_{\Gr}$ for the expression obtained by evaluating the individual triangles first. The comparison~$d_w\colon w_{\Gr}\Rightarrow E(w_{\Sg})$ is defined by the recursion
\begin{equation}\label{frames}
 \begin{aligned}
 d_A&=1,\qquad d_1=1,\\
 d_{w\se v}&=c_{w_{\Sg},v_{\Sg}}\circ(d_w\sm d_v),
 &d_{w\tens v}&=P_0(d_w,d_v).
 \end{aligned}
\end{equation}
On a tetrahedron set
\begin{equation}\label{nerve}
                         p(\Gamma)=d_R^{-1}\circ E\Gamma\circ d_L .
\end{equation}

\begin{lemma}\label{pent}
A labelled four-dimensional boundary in~$N\Sg$ satisfies its pentagon if and only if the image boundary satisfies the Gray pentagon.
\end{lemma}

\begin{proof}
For a top cell~$z\colon w_{\Sg}\Rightarrow v_{\Sg}$ take its label in the coordinates~$(w,v)$ to be~$d_v^{-1}\circ Ez\circ d_w$. Adjacent comparisons cancel under top composition. Stacking and tensoring in these coordinates give~$\sm$ and~$P_0$ by~\eqref{transport}. Rebracketing a stack leaves its comparison unchanged by~\eqref{coc}. For a rectangle let~$w$ be the row expression on the left of~\eqref{rect} and~$v$ the column expression on the right. Equation~\eqref{block} and naturality of~$\chi$ give
\[
                              d_w=d_v\circ\chi
\]
with the interchanger of the evaluated expressions. Hence the identity between the two equal diagrams becomes~$\chi$ from rows to columns, or~$\chi^{-1}$ in reverse. This accounts for the middle step of the short route. All the other steps in~\eqref{routes} are tetrahedra in context. Both pastings therefore transform into the indicated Gray pastings with the same outside coordinates. Those comparisons are invertible and~\eqref{top} is injective, proving both implications.
\end{proof}

\subsection{Boundary lifts and a contraction}

\begin{proposition}\label{fib}
The simplicial map~$p\colon N\Sg\to N\Gr$ is a trivial Kan fibration. It admits a section~$s$ and a fibrewise simplicial homotopy from the identity to~$sp$ fixing~$sN\Gr$ pointwise.
\end{proposition}

\begin{proof}
The formulas commute with restriction. Degenerating the vertex gives~$I$, and degenerating an edge gives~$\lambda$ or~$\rho$, with~$\lambda_I=\rho_I=m$. These evaluate to the prescribed identities. For a triangle~$A\colon uv\to w$ the three degeneracies, in order of the repeated vertex, are the pastings
\begin{align*}
 (\lambda_u\tens1_v)\se A
   &\Longrightarrow\lambda_{uv}\se A
    \Longrightarrow(1_I\tens A)\se\lambda_w,\\
 (\rho_u\tens1_v)\se A
   &\Longrightarrow(1_u\tens\lambda_v)\se A,\\
 (A\tens1_I)\se\rho_w
   &\Longrightarrow\rho_{uv}\se A
    \Longrightarrow(1_u\tens\rho_v)\se A .
\end{align*}
The first uses the inverse of~$K^\lambda$ and inverse naturality of~$\lambda$. The second uses~$K_{u,v}^{-1}$, and the last uses naturality of~$\rho$ and the inverse of~$K^\rho$. In~\eqref{nerve} each pasting becomes the identity on~$EA$ by~\eqref{theta} and the preceding comparison calculation. All higher degeneracies are determined by their boundaries. This proves simpliciality.

Consider a lifting problem against~$\partial\Delta^n\hookrightarrow\Delta^n$. In degree zero there is one vertex. In degree one lift~$f$ by~$[f]$. In degree two lift~$a$ on the specified boundary by~$[p_{01}p_{12},p_{02};a]$. In degree three there is exactly one lift by~\eqref{top} and~\eqref{nerve}. In degree four existence and uniqueness follow from Lemma~\ref{pent}, and in higher degrees from 4-coskeletality. This proves the trivial fibration assertion. Using the displayed choices in degrees one and two gives the section~$s$. They agree with the low degeneracies by~\eqref{unitors}, and uniqueness settles all higher identities.

Here is an explicit contraction. An~$n$-simplex of~$N\Sg\times\Delta^1$ consists of~$x$ and a nondecreasing string of bits. Work over~$p(x)$. Keep the original word on an edge of colour~$00$ and use the one-letter lift on every other edge. Keep each original triangle of colour~$000$. On every other triangle use the positive box with the new boundary and the original evaluated label. All remaining lifts exist uniquely. The rule commutes with faces. A degeneracy repeats both a vertex and its bit. It gives~$I$ on the repeated edge. The mixed degeneracies of an edge~$u$ are~$(s_0u,001)$ and~$(s_1u,011)$, giving~$\lambda_{[|u|]}$ and~$\rho_{[|u|]}$, respectively. Higher compatibility again follows by uniqueness. The two ends are~$\id$ and~$sp$, and no simplex of the section moves.
\end{proof}

\subsection{Relabelling and naturality}\label{nat}

A noninjective relabelling can turn two different positive generators into the same one, exposing a new cancellation. Nevertheless the section in Proposition~\ref{fib} has strict naturality.

\begin{proposition}\label{functor}
A strict Gray-functor~$F\colon\Gr\to\Gr'$ induces a strict 2-functor~$F_*\colon\C\to\C'$ preserving the tensor and the chosen unit data. These functors preserve composition and identities on the nose, and
\[
                        N\Sigma F_*\,s=s'\,NF .
\]
In particular~$p'N\Sigma F_*$ and~$(NF)p$ are simplicially homotopic relative to the section.
\end{proposition}

\begin{proof}
Relabel words and signed boxes, keeping widths and signs. This preserves each existing move and therefore defines~$F_*A$ on diagrams. Put
\[
 \kappa_A^F=r'_{F(\nf(A))}\colon F(EA)\Longrightarrow E'(F_*A),
 \qquad E'(F_*z)=\kappa_{A'}^F\circ F(Ez)\circ(\kappa_A^F)^{-1}
\]
for~$z\colon A\Rightarrow A'$. Normalizing before or after relabelling, and using Theorem~\ref{nf} in the target, gives
\begin{align*}
 \kappa^F_{A\se B}\circ F(c_{A,B})
     &=c'_{F_*A,F_*B}\circ(\kappa^F_A\sm\kappa^F_B),\\
 \kappa^F_{A\tens B}&=P'_0(\kappa^F_A,\kappa^F_B),\\
 \kappa^{DF}_A&=\kappa^D_{F_*A}\circ D(\kappa^F_A)
\end{align*}
for a further strict Gray-functor~$D$. In the middle line normalize each column separately. Substitution in~\eqref{transport} proves strict preservation of both operations, and the last identity proves functoriality. On neutral diagrams the comparison is an identity. Moreover~$\kappa^F_{1_I\tens A}=\kappa_A^F=\kappa^F_{A\tens1_I}$ by the second identity and strict Gray units. Hence~\eqref{theta} for the unitors is preserved by the first identity, and all chosen unit data are preserved.

For a history of positive boxes only, relabelling creates no new reduction in a normal list. Thus~$\kappa^F$ is an identity on the triangles of~$s$ and on their composites. Formula~\eqref{frames} then commutes strictly with~$F$ on their boundaries. Equation~\eqref{nerve} and uniqueness of lifts prove the asserted naturality. Composing the contraction of Proposition~\ref{fib} with~$p'N\Sigma F_*$ proves the relative homotopy.
\end{proof}

This difference between evaluation and its section is real. Take the one-object, one-1-cell Gray-groupoid whose 2-cells form a group~$J$ under stacking, with a unique 3-cell between any two. Use~$P_0(a,b)=ab$ with the unique invertible compositor~$abcd\Rightarrow acbd$. All coherence holds by uniqueness. Let~$F$ come from the projection~$S_3\times C_2\to S_3$. On two wires execute a unary box on the right, two full-width boxes~$a,\bar b$, and a unary box on the left. Take~$a,b\colon II\to II$ positive with labels~$(e,0),(e,1)$, respectively, where~$e\in S_3$ is the identity. The list is normal. Its relabelling cancels the middle pair and exchanges the two unary boxes. For projected labels~$x=(12)$ on the left and~$y=(23)$ on the right, the projected evaluation is~$yx$, while evaluation after relabelling is~$xy\ne yx$. Such a diagram is a triangle with edge words~$I,I,II$.

\begin{proof}[Proof of Theorem~\ref{main}]
Proposition~\ref{semi} and Section~\ref{unit-sec} give the stated algebraic structure. The unit criterion of Section~\ref{gray} and Proposition~\ref{fib} give the two weak equivalences in~\eqref{span}. Realization preserves these weak equivalences, and all maps preserve the chosen vertex. In the forward direction~$s\eta$ is natural on reduced Kan 3-types by Proposition~\ref{functor}.
\end{proof}

\section{The crossing and the fundamental group actions}\label{actions}

Write~$Z=N\Sg$. By the description of homotopy groups of bicategorical groups~\cite[\S5.1]{CH}, or by taking based simplices in~$N\Gr$ and using~$p$, we have
\begin{equation}\label{groups}
 \begin{aligned}
 G=\pi_1Z&=\Ob(\C)/{\simeq}\ \iso H/{\sim},\\
 A=\pi_2Z&=\pi_0\End_\C(I)\ \iso\pi_0\End_\D(1),\\
 B=\pi_3Z&=\Aut_\C(1_I)\ \iso\Aut_\D(1_1).
 \end{aligned}
\end{equation}
Here~$h\sim k$ means there is a 2-cell~$h\Rightarrow k$ in~$\Gr$. The notation~$\End$ denotes the groupoid of endo-arrows and their 2-isomorphisms. A based triangle upstairs has boundary~$II\to I$, and composing first with~$m^{-1}$ identifies it with an endo-arrow of~$I$. A based tetrahedron has all triangle faces~$m$. In~\eqref{nerve} its value is an automorphism of~$1_1$. These conventions fix the identifications, including the orientation in degree three. We use additive notation for~$A$ and~$B$.

\subsection{Recovering the crossing}

In~$\End_\D(1)$ put
\[
             \beta^{\Gr}_{f,g}=\chi_{1,f;g,1}\colon f\se g\Longrightarrow g\se f .
\]
This is a braiding by naturality, cubical normalization and the two string expansions of Section~\ref{gray}. The first event acts on the right strand.

\begin{proposition}\label{cross}
Evaluation is a braided strong monoidal equivalence
\[
          (\End_\C(I),\se)\longrightarrow(\End_\D(1),\se)
\]
for the weak-unit braiding, with tensor comparison~$c$.
\end{proposition}

\begin{proof}
The underlying equivalence and the monoidal constraints follow from Proposition~\ref{semi}. To define~$\beta_{a,b}$, precompose by~$m$ and form the pasting
\begin{align*}
 m\se a\se b
   &\Longrightarrow(1_I\tens a)\se m\se b\\
   &\Longrightarrow(1_I\tens a)\se(b\tens1_I)\se m\\
   &=(b\tens1_I)\se(1_I\tens a)\se m\\
   &\Longrightarrow(b\tens1_I)\se m\se a
    \Longrightarrow m\se b\se a .
\end{align*}
The first two arrows use the inverse naturality squares of~$\lambda$ and~$\rho$, respectively. The last two use their forward squares. Precomposition by~$m^{-1}$ removes~$m$ strictly.

This is the mate form of the weak-unit construction in~\cite[Lemmas~1.4,~1.8 and (2)]{JK}. To identify the canonical comparison~$1_I\tens m\Rightarrow m\tens1_I$, use~$K_{I,v}$ and~$K_{v,I}$ for the left and right constraint cells in~\cite[Lemma~3.1]{JKC}. With these choices~$K_{I,I}$ satisfies the defining equation~\cite[\S3.5, (9)]{JKC} by neutrality. That equation determines the comparison uniquely. In the defining square equation~\cite[(1)]{JK}, insert the coordinates~\eqref{frames}. The terms involving multiplication have identity labels, and the only moving endomorphism crosses identities. Equation~\eqref{theta} makes the two sides equal. Faithfulness and the uniqueness in that equation identify the left square, and the right square follows by reflection. The mate operations use the strict inverse of~$m$ with identity unit and counit.

In the same coordinates the four outer moves have identity labels. The middle equality goes from right-first to left-first, so it gives~$\chi_{1,Ea;Eb,1}$ by~\eqref{block}. Removing the initial~$m$ in these coordinates amounts to cancelling an identity. Thus
\begin{equation}\label{braid}
                  E(\beta_{a,b})\circ c_{a,b}
                       =c_{b,a}\circ\beta^{\Gr}_{Ea,Eb}.
\end{equation}
In particular naturality and the two hexagons follow also by faithfulness and~\eqref{coc}.
\end{proof}

\subsection{Transport of labels}

For~$h\in H$ put~$T_h(f)=hfh^{-1}$, using 1-cell whiskering, and use the same formula on top cells. This is strict monoidal. It preserves the crossing because in two adjacent conjugates the middle whiskers~$h^{-1}h$ cancel, and whiskering is compatible with the interchanger. Moreover~$T_hT_k=T_{hk}$.

For~$\alpha\colon h\Rightarrow k$ and~$f\colon1\Rightarrow1$ the interchangers give
\[
 \alpha\se(T_h(f)k)
 \Longrightarrow (T_h(f)h)\se\alpha
   =(hf)\se\alpha\Longrightarrow\alpha\se(kf).
\]
Cancel~$\alpha$ at the start and whisker on the right by~$k^{-1}$. This gives an isomorphism~$T_h(f)\Rightarrow T_k(f)$, natural in~$f$ and the identity at~$1_1$. Hence both actions in~\eqref{groups} factor through~$G$.

These are the loop actions with transport from the terminal vertex to the initial vertex. For a direct check take a based~$n$-simplex with label~$z$ in the Gray nerve, for~$n=2,3$. Triangulate~$\Delta^n\times\Delta^1$ by the ordered product. Put~$1$ on horizontal edges,~$h$ on edges changing layer, and use the projection to~$\Delta^1$ on the sides. Put~$z$ on the top,~$T_hz$ on the bottom, and~$hz$ on each mixed~$n$-face projecting bijectively to~$\Delta^n$. All remaining higher labels are identities. In a maximal simplex the projection repeats one index. Deleting its two occurrences gives the two contributing faces, one on each side of the equality, with equal transported labels since~$(T_hz)h=hz$. In dimension two this says the tetrahedral composites agree, and in dimension three it is the pentagon with identity exchange. The resulting prism gives the asserted transport.

We shall need a coordinate for automorphisms away from the unit. For~$v\colon f\Rightarrow k$ in~$\Gr$ and~$\omega\colon v\Rightarrow v$ set
\begin{equation}\label{translate}
 \tau_v(\omega)=(1_{v^{-1}}\sm\omega)k^{-1}\in B,\qquad
 \tau_v^{-1}(b)=1_v\sm(bk).
\end{equation}
The last~$k^{-1}$ in the first expression is a right whisker. The group~$B$ is abelian by interchange. Naturality of the interchanger with one identity 2-cell gives
\[
                  (bf)\sm1_v=1_v\sm(bk).
\]
Consequently~$\tau$ is unchanged by stacking on either side and by conjugation along an invertible top cell. A right whisker has no effect, and a left whisker~$h$ acts by~$[h]\in G$. These rules follow by substituting~\eqref{translate}, moving~$b$ past the attached cell by the displayed equality and cancelling the terminal whisker. They hold upstairs by applying~$E$, because the changes in~\eqref{transport} are conjugations. The same argument for 2-cells modulo 3-isomorphism gives the analogous rules for~$A$.

For~$a=[f]\in A$ define
\begin{equation}\label{Q}
               Q(a)=\tau_{f\se f}(\beta^\Gr_{f,f})\in B .
\end{equation}
By naturality and~\eqref{braid} this is independent of the representative and can be computed in~$\C$. Conjugation preserves the braiding, so~$Q(ga)=gQ(a)$. The two hexagons show that~$Q(a+a')-Q(a)-Q(a')$ is the translated double crossing, additive in each variable. In particular its value at~$(a,a)$ is~$2Q(a)$, so~$Q(-a)=Q(a)$ and~$Q$ is quadratic. This is the trace of the braided categorical group~\cite{Bra}.

\section{Postnikov coordinates inside the nerve}\label{post-sec}

We use initial-vertex coordinates for local coefficients. An edge~$ij$ transports from~$j$ to~$i$ by the left action of~$g_{ij}$. In a twisted coboundary~$\delta$ only the zeroth face requires transport. Fix a simplicial map~$V\to BG$ specifying the flat edge labels and a left~$G$-module~$D$. For~$r\ge2$ and a normalized~$(r+1)$-cocycle~$z$ on~$V$ with these coefficients write
\[
                         K(D,r)\times_z V
\]
for the following simplicial set. Over~$v\colon\Delta^n\to V$ take all normalized local~$r$-cochains~$c$ on~$\Delta^n$ with~$\delta c=v^*z$. Operators pull back cochains, giving zero on repeated indices. The projection is a Kan fibration with fibre~$K(D,r)$. Indeed, extend a prescribed cochain on a horn arbitrarily. Its coboundary error is a relative cocycle, hence a relative coboundary since the horn inclusion is a homotopy equivalence and the local system on the simplex is trivializable. Subtract a relative primitive. When~$V$ is a connected~$(r-1)$-type,~$[z]$ is the next Postnikov invariant in the convention~$\delta c=z$~\cite[Chapter~VI]{GJ}.

In particular, given normalized representatives~$h\in Z^3(G;A)$ and~$t\in Z^4(P_h;B)$, the usual tower has the form
\begin{equation}\label{post}
       P_h=K(A,2)\times_h BG,\qquad
       K_t=K(B,3)\times_t P_h .
\end{equation}
We use the cochain definition above for all face maps. To compare signs with~\cite[Proposition~5.12, p.~2043, after (41)]{CH}, consider just the~$B$-coordinates. The five transported face entries in that notation are~$u_4$, $u_3+u_4$, $u_2+u_3$, $u_1+u_2$ and~$u_1-t_{\rm CH}$. Their alternating sum is~$-t_{\rm CH}$, so in those coordinates our~$t$ is~$-t_{\rm CH}$. The equations, on every increasing subset of vertices of the indicated size, are~$g_{ij}g_{jk}=g_{ik}$ and
\begin{align}
 g_{ij}a_{jkl}-a_{ikl}+a_{ijl}-a_{ijk}
       &=h(g_{ij},g_{jk},g_{kl}),\label{h}\\
 g_{ij}b_{jklm}-b_{iklm}+b_{ijlm}-b_{ijkm}+b_{ijkl}
       &=t((g,a)|_{ijklm}).\label{t}
\end{align}
We now construct these cochains from~$\C$ and a simplicial inclusion of the resulting model into~$Z$. The choices below produce coordinates for the invariants of~$Z$. They need not reproduce particular input cochains verbatim.

\subsection{The two-stage and the first class}

Let~$\overline\C$ have the objects of~$\C$ and arrows modulo 2-isomorphism. It is a monoidal groupoid, with unitors induced by~\eqref{unitors}. Tensor translation by any object is an equivalence, since objects have inverses up to isomorphism. Put~$Y=N\Sigma\overline\C$. A simplex of~$Y$ consists of edges and triangle classes with the two tetrahedral composites equal.

\begin{lemma}\label{stage}
The projection~$q\colon Z\to Y$ is a Kan fibration,~$Y$ is a Kan 2-type modelling~$P_2 Z$, and the fibre has type~$K(B,3)$.
\end{lemma}

\begin{proof}
In~$Y$ a two-dimensional horn can be filled by composing edges or by using a tensor inverse. For a three-dimensional horn the missing triangle class is uniquely determined. The tetrahedral equality allows cancellation of the known isomorphisms, and full faithfulness of tensor translation determines a whiskered triangle. In dimension four the other four equalities imply the fifth by following the five bracketings around the pentagon. Cancellation of the outer isomorphisms and faithfulness of any exterior tensor translation recover the missing equality. Higher horns contain every tetrahedron. There is one vertex, with the identity available for one-dimensional horns. Thus~$Y$ is Kan with unique horn fillers above dimension two.

For~$q$, lift edges unchanged and take a representative for each required triangle. In higher relative horn problems fill first in~$Z$, which is Kan by Proposition~\ref{fib} and Section~\ref{gray}. Its projection is the prescribed filler by uniqueness in~$Y$. Finally the quotient preserves the group of object classes and the endomorphism classes of~$I$, hence induces isomorphisms on~$\pi_1$ and~$\pi_2$ by~\eqref{groups}. The homotopy sequence gives the fibre assertion.
\end{proof}

Choose a word~$p_g$ for each~$g\in G$, with~$p_1=I$, and arrows~$r_{g,j}\colon p_g p_j\to p_{gj}$ in~$\overline\C$, using the unitors on the two axes. For an object~$v$ identify~$A$ with~$\Aut_{\overline\C}(v)$ by
\[
              a\longmapsto \lambda_v^{-1}\se(a\tens1_v)\se\lambda_v .
\]
This is an isomorphism by tensor translation. Write~$r+a$ for postcomposition with this automorphism of the target. For three elements~$g,j,k$ put
\[
 L=(r_{g,j}\tens1)\se r_{gj,k},\qquad
 R=(1\tens r_{j,k})\se r_{g,jk}.
\]
Define~$h(g,j,k)$ by~$L=R+h(g,j,k)$, so the terminal automorphism is~$R^{-1}\se L$. The unit modifications give normalization. For decorated triangles the increment to~$L$ is~$a_{012}+a_{023}$ and that to~$R$ is~$g_{01}a_{123}+a_{013}$ by Section~\ref{actions}. Equality is exactly~\eqref{h}.

Comparing the two routes between extreme bracketings of four inputs in~$\overline\C$ now gives
\[
 g h(j,k,l)-h(gj,k,l)+h(g,jk,l)-h(g,j,kl)+h(g,j,k)=0 .
\]
Indeed the first, third and last terms come from the long route, the other two from the short one. Changing~$r$ to~$r+c$ changes~$h$ to~$h-\delta c$. Transporting the chosen words along isomorphisms, taken to be the identity at~$I$, leaves the differences unchanged by cancellation of internal isomorphisms.

The map
\begin{equation}\label{base}
 i\colon P_h\hookrightarrow Y,\qquad
 g_{ij}\longmapsto p_{g_{ij}},\qquad
 a_{ijk}\longmapsto r_{g_{ij},g_{jk}}+a_{ijk}
\end{equation}
is therefore simplicial. It induces the identity on the groups~$G,A$ and is a weak equivalence of 2-types over~$BG$. This identifies~$[h]$ with~$k_3$. Thus no multiplicative section of~$H\to G$ is needed.

\subsection{The second class and its cocycle equation}

For every triangle of~$Y$ choose a representing diagram. For every tetrahedron choose a top cell~$\Gamma\colon L\Rightarrow R$ between the resulting composites. Such a cell exists since these agree in~$\overline\C$. Choose on nondegenerate simplices and extend by degeneracies, using the specified unit data. This gives a section of~$q$ through dimension three. For fixed boundaries the choices of~$\Gamma$ form a torsor for~$B$ via postcomposition and~\eqref{translate}. Denote a translated choice by~$\Gamma+b$.

On a 4-simplex~$y$ let~$\mathcal L_y,\mathcal R_y$ be the long and short top pastings in~\eqref{routes}, respectively, using the chosen cells. Use~$\tau$ on their common target, with evaluation understood, to set
\begin{equation}\label{defect}
                t_Y(y)=\tau\bigl(\mathcal R_y\circ\mathcal L_y^{-1}\bigr).
\end{equation}
The sign is fixed by the fact that~$\mathcal L_y+t_Y(y)=\mathcal R_y$. When the five tetrahedra are decorated by~$b$, the two increments are
\[
        b_{0123}+b_{0134}+g_{01}b_{1234}
        \qquad\text{and}\qquad b_{0234}+b_{0124}.
\]
Only the face opposite the initial vertex acquires a left whisker. All internal changes of coordinates are conjugations, which disappear under~$\tau$. Thus a decorated boundary fills exactly when~$\delta b=t_Y(y)$.

\begin{theorem}\label{recover}
The function~$t_Y$ is a normalized local 4-cocycle representing~$k_4$ on~$Y$. With~$t=i^*t_Y$ the cochain model~\eqref{post} admits a simplicial inclusion~$K_t\hookrightarrow Z$ which is a weak equivalence. Its image is a simplicial strong deformation retract of~$Z$.
\end{theorem}

\begin{proof}
On a degenerate 4-simplex the chosen data are the faces of a degenerate lift, so~$t_Y$ vanishes there. To prove the cocycle equation take any~$y\colon\Delta^5\to Y$. On this particular simplex put
\[
 b_{0ijk}=0,\qquad b_{ijkl}=g_{0i}^{-1}t_Y(y|_{0ijkl})
                 \quad(0<i<j<k<l).
\]
Then~$\delta b=t_Y$ holds on each 4-face containing vertex~$0$. Use the decorated tetrahedra to lift these five faces. They agree on their intersections and hence form a horn over~$y$. By Lemma~\ref{stage} the horn fills, so its missing face also satisfies the equation, with exactly the indicated tetrahedra. Now~$\delta^2 b=0$ proves~$\delta t_Y=0$ on~$y$.

The chosen triangles and the tetrahedra~$\Gamma+b$ define an inclusion over~$Y$,
\begin{equation}\label{twisted-embed}
                   K(B,3)\times_{t_Y}Y\hookrightarrow Z .
\end{equation}
All compatibility conditions are the just-proved filling equations. On the fibre over the vertex the triangle is~$m$ and the reference tetrahedron is degenerate. In the coordinates of~\eqref{nerve} its translation by~$b$ represents exactly~$b\in B$. Thus the map of fibres induces the identity on~$\pi_3$ and is a weak equivalence of spaces of type~$K(B,3)$. Comparing the fibration sequences shows that~\eqref{twisted-embed} is a weak equivalence, identifying the second class. Pulling the twisted fibration back along~\eqref{base} gives~$K_t$. The base map is a weak equivalence and the fibre is unchanged, so~$K_t\hookrightarrow Z$ is again a weak equivalence.

This last inclusion is a trivial cofibration of Kan complexes. Lifting against~$K_t\to *$ gives a retraction. The union of~$Z\times\partial\Delta^1$ and~$K_t\times\Delta^1$ in~$Z\times\Delta^1$ is a trivial cofibration by the pushout product axiom. Extending the two end maps and the constant homotopy on~$K_t$ into~$Z$ gives the relative homotopy.
\end{proof}

Replacing the chosen tetrahedra by~$\Gamma+c$ changes~$t_Y$ to~$t_Y-\delta c$. If the triangle representatives change, first choose isomorphisms between old and new representatives, trivial on degeneracies. They induce isomorphisms~$\gamma_L,\gamma_R$ on each tetrahedral boundary. Transport~$\Gamma$ to~$\gamma_R\circ\Gamma\circ\gamma_L^{-1}$. For degenerate tetrahedra this gives the required degeneracies by naturality of the unit constraints. The internal factors cancel in the pentagon by interchange. Only a conjugation remains in~\eqref{defect}, so the defect is unchanged. Comparing with any other tetrahedral choices now gives a coboundary. The construction uses every labelled triangle, including those away from the chosen~$r_{g,j}$.

\subsection{Restriction to the universal cover}

Let~$\widetilde Y\simeq K(A,2)$ be the universal cover of the two-stage. Fix a lift of the vertex and use path transport from it to trivialize the pulled-back system with fibre~$B$. Identify the second homotopy groups by the covering projection. We identify~$H^4(\widetilde Y;B)$ with the group of homogeneous quadratic maps~$A\to B$ by testing on~$K(\Z,2)$. In fact Whitehead's exact sequence~\cite[\S\S10 and~13]{Wh} gives
\[
 H_3(K(A,2);\Z)=0,\qquad H_4(K(A,2);\Z)\iso\Gamma_2(A),
\]
where~$\Gamma_2$ is the universal quadratic functor. The universal coefficient theorem identifies the desired group with~$\operatorname{Hom}(\Gamma_2(A),B)$. The quadratic generators are the images of the degree-four generator of~$K(\Z,2)$ dual to~$u^2$, for~$u$ its universal integral class of degree two.

\begin{theorem}\label{trace}
For~$a\in A$ let the based map~$j_a\colon K(\Z,2)\to\widetilde Y$ induce~$1\mapsto a$. In the conventions of~\eqref{routes} and~\eqref{t},
\begin{equation}\label{trace-eq}
                     j_a^*(k_4|_{\widetilde Y})=-Q(a)\,u^2 .
\end{equation}
Thus the restriction to the universal cover corresponds to~$-Q$.
\end{theorem}

\begin{proof}
Represent~$a$ by~$f\colon1\Rightarrow1$ in~$\Gr$. Write~$n_{ijk}$ for the universal integral triangle cocycle on~$K(\Z,2)$. Use identity edges in~$N\Gr$ and triangles~$f^{n_{ijk}}$ with powers taken under stacking. On each tetrahedron~$L=R$ strictly by~$\delta n=0$, so the identity is a reference top cell. These data lift through dimension three by~$s$. After projecting by~$q$ they define the map to~$Y$ in all degrees, since its simplices are determined by edges, triangles and the tetrahedral equalities. Its based lift to~$\widetilde Y$ represents~$j_a$ by~\eqref{groups}.

Compute the defect of these reference choices over~$K(\Z,2)$. Apply the change-of-representative argument for~\eqref{defect} to the pullback fibration on~$K(\Z,2)$. The choices are indexed by simplices of this domain, so even for torsion~$a$ the power~$f^r$ need not depend only on~$ra$. By Lemma~\ref{pent} in comparison coordinates the long route is an identity. The only contribution on the short route is~$(\beta^\Gr_{f^{n_{234}},f^{n_{012}}})^{-1}$. The two hexagons give, after translation,
\[
              \tau(\beta^\Gr_{f^r,f^s})=rs\,Q(a)
\]
for all integers~$r,s$. Indeed, the powers commute strictly with each other, the value is additive in each exponent, and the value at~$(1,1)$ is~$Q(a)$. Consequently the defect is~$-n_{012}n_{234}Q(a)$, the negative of the indicated cup square. This proves~\eqref{trace-eq}.
\end{proof}

\section{Three tests for the second invariant}\label{examples}

A pentagon defect can be visible on the universal cover, come from the group alone, or mix edge and triangle coordinates. We use the cohomology Serre spectral sequence~\cite[Chapter~5]{McC} with coefficients pulled back from the base. In the skeletal filtration, trivializing the system over each base simplex gives fibre cohomology with coefficients at its initial vertex. The zeroth face transports coefficients. The filtered Alexander--Whitney product pairs the sequences into the one for the tensor product system. Write~$C_2$ in bits with addition modulo two. Products of bits appearing in integral cochains are ordinary integer products.

\subsection{The projective plane}

Let~$X=P_3\RP^2$. Its first three groups, with their actions, are
\[
          G=C_2,\qquad A=\Z_{\rm sign},\qquad B=\Z_{\rm triv}.
\]
The deck transformation of~$S^2$ has degree~$-1$. Postcomposition by a degree~$d$ map multiplies the Hopf invariant on~$\pi_3S^2$ by~$d^2$, since the defining cup square rescales by~$d^2$~\cite[\S4.B]{Hat}. This gives the trivial action on~$B$.

The first class is nonzero. In fact, if it vanished, the twisted two-stage~$P=P_2\RP^2$ could be taken with~$h=0$. The universal triangle cochain in~\eqref{h} would give a class in~$H^2(P;\Z_{\rm sign})$ restricting to the fundamental class on~$K(\Z,2)$. Pulling back to~$\RP^2$ and then to~$S^2$ would give a generator, since the map of covers is an isomorphism on~$\pi_2$. But the orientation double cover has image~$2\Z$ on degree-two cohomology with orientation coefficients because the two lifts of a local orientation contribute with the same sign. This is a contradiction. In normalized group cochains a representative is
\[
                            h(g,j,k)=gjk .
\]
Indeed the only possibly nonzero coboundary value is~$-1+1=0$ on four ones. A normalized 2-cochain has coboundary equal to twice the negative of its value on~$(1,1)$ at three ones, so~$H^3(C_2;\Z_{\rm sign})=\Z/2$.

In this example one can determine the entire fourth cohomology of the two-stage in local coefficients. For any~$C_2$-module~$M$ the Serre transgression for~$K(\Z,3)\to X\to P$ is an isomorphism
\begin{equation}\label{rptrans}
                   d_4\colon M^{C_2}\ \xrightarrow{\ \iso\ }\ H^4(P;M).
\end{equation}
Indeed, a CW model for~$X$ is built from~$\RP^2$ by attaching cells of dimensions at least five, so~$H^3(X;M)=H^4(X;M)=0$. The fibre has vanishing cohomology in degrees one and two. Thus the only possible differential leaving~$(0,3)$ or entering~$(4,0)$ is the displayed one. Its source is as stated since~$C_2$ acts trivially on~$B$.

Apply the same argument to the covering tower of~$P_3S^2$. Naturality identifies restriction to the cover in~\eqref{rptrans} with~$M^{C_2}\hookrightarrow M$. For~$M=\Z$ with trivial action, the identity of the fibre group transgresses to the Postnikov class up to the orientation sign. Equivalently, in~\eqref{t} the fibre coordinate has coboundary the pullback of~$t$. Hence~$k_4$ is determined by its restriction~$\pm u^2$, and Theorem~\ref{trace} gives~$Q(1)=\pm1$. The double crossing has value~$\pm2$.

The third homotopy group can also carry a nontrivial action. Take the homotopy fibre product of~$X$ over~$BC_2$ with the Borel fibration of~$K(\Z,3)$ under negation. This keeps~$G,A,k_3$ and gives~$B=\Z_{\rm triv}\oplus\Z_{\rm sign}$. Projection retains the preceding class in the first summand. The second component vanishes by~\eqref{rptrans}.

\subsection{An edge class}

Take~$G=C_2$,~$A=0$ and~$B=\F_2$ with trivial action. The cocycle~$t(g,j,k,l)=gjkl$ on~$BC_2$ is the fourth power of the degree-one class. Its value on four ones is~$1$, while the coboundary of any normalized 3-cochain vanishes there. The zero class and this class give different pointed 3-types with the same groups, actions and universal cover~$K(\F_2,3)$. Their unit self-crossings both vanish. Here no triangle coordinates are needed.

\subsection{A mixed class with sign coefficients}

Keep~$G=C_2$ and~$A=\Z_{\rm sign}$ as in the projective plane, but now set~$h=0$ and~$B=\Z_{\rm sign}$. The two-stage
\[
      \pi\colon P=EC_2\times_{C_2}K(\Z,2)\longrightarrow BC_2
\]
has a zero section. In the cochain model the normalized triangle coordinate represents~$U\in H^2(P;\Z_{\rm sign})$ restricting to the universal generator on the fibre. Let~$c(g,j)=gj$ be the integral carry cocycle with trivial coefficients. Associativity of addition with carries gives~$\delta c=0$, and~$[c]$ generates~$H^2(C_2;\Z)=\Z/2$ since normalized coboundaries take even values on~$(1,1)$.

\begin{proposition}\label{mixed}
The group~$H^4(P;\Z_{\rm sign})$ is cyclic of order two, generated by~$\pi^*[c]\smile U$. A representative in initial-vertex coordinates is
\begin{equation}\label{mixed-form}
            t_{01234}=g_{01}g_{12}(-1)^{g_{02}}a_{234}.
\end{equation}
This cocycle vanishes on the zero section and on the fibre. Its pullback to the universal cover is a coboundary.
\end{proposition}

\begin{proof}
The sign in~\eqref{mixed-form} transports the triangle from vertex~$2$ to vertex~$0$. For this particular carry cocycle~$g_{02}=0$ whenever the first factor is nonzero. The cup product is closed since both factors are closed. The first factor vanishes on the fibre and the second on the section.

On the universal cover~$EC_2\times_{BC_2}P$ write~$x_i$ for the vertex bits, so~$g_{ij}\equiv x_i+x_j\pmod 2$. In integers put~$D_{ij}=x_i(1-x_j)$. Since~$2D_{ij}=g_{ij}+x_i-x_j$, taking coboundaries gives~$\delta D=\pi^*c$ on the cover. Thus the lifted cocycle is~$\delta(D\smile a)$. It need not vanish pointwise. For consecutive edge bits~$(1,1,0,0)$ take~$a_{034}=1$ and all other~$a_{0ij}=0$. Then~$\delta a=0$ gives~$a_{234}=1$, so~$t=1$ on either lift.

In the cohomology Serre spectral sequence with the indicated coefficients the only possible terms in total degree four are
\[
 E_2^{4,0}=H^4(C_2;\Z_{\rm sign})=0,\qquad
 E_2^{2,2}=H^2(C_2;\Z)=\Z/2,\qquad
 E_2^{0,4}=(\Z_{\rm sign})^{C_2}=0.
\]
Indeed the fibre has cohomology~$\Z[u]$, with negation acting by~$-1$ on~$u$ and trivially on~$u^2$. The coefficient sign cancels the first action. The group cohomology values follow from the periodic resolution with alternating difference and norm maps. No differential enters~$(2,2)$ since the odd fibre rows vanish and higher sources have negative first index. The only possible outgoing differential is~$d_3$ into the base row. The section makes pullback from the base injective, so this differential is zero. Multiplication by the fibre generator represented by~$U$ carries~$[c]$ to the generator of~$E_2^{2,2}$, by the product pairing with local coefficients. This proves the claim.
\end{proof}

Using this class or zero in~\eqref{post} gives inequivalent 3-types, since no automorphism of a two-stage with coefficients sends zero to a nonzero class. Their two actions, first class and unit traces agree. In fact a formula depending only on the four group elements would be pulled back from~$BC_2$ and would be detected by the section. The triangle in~\eqref{mixed-form} is essential.

There is a cochain explanation for the contrast with~\eqref{rptrans}. Changing the first class from zero to the nonzero class of the projective plane changes~$H^4(P;\Z_{\rm sign})$ from~$\Z/2$ to zero. On the latter two-stage the triangle coordinate now satisfies~$\delta a=\pi^*h$, so the same candidate has
\[
                    \delta(\pi^*c\smile a)=\pi^*(c\smile h).
\]
The cocycle~$c\smile h$ on~$BC_2$ represents a nonzero class. Its value on five ones is~$1$, while a normalized coboundary with sign coefficients has even value there. Thus the pullback of this base cocycle is exact, but the mixed formula itself is no longer closed.

\clearpage
\section{Finite verification}\label{checks}

The file \texttt{anc/check\_connected3.py} checks the signed rules in a one-object, one-1-cell Gray-groupoid. Its 2-cells are integers under addition, with automorphism group~$\Z$ at each integer and no top cells between distinct integers. All top compositions add labels. Take
\[
                  P_0(x,y)=x+y,\qquad\chi_{x,y;z,w}=yz.
\]
The compositor axiom is~$yz+(y+w)v=wv+y(z+v)$. For two rows~$(x,y,z)$ and~$(u,v,w)$ both ternary bracketings give~$yu+zu+zv$. Naturality follows from commutativity, and the cubical unit conditions follow from multiplication by zero. Thus these are valid Gray comparisons. The self-crossing at the integer 2-cell~$x=1$ has value~$1$ and its square has value~$2$, so this test detects the distinction between a crossing and its inverse.

Use one wire type, with one positive box of each input and output width~$(r,s)\in\{1,2\}^2$, labelled~$2r+s-2$. Give its formal inverse the negative label. In a mixed branching the two swaps with the inverse pair contribute~$xy+(-x)y=0$. For each history the script branches over every forward step, caching intermediate results. It checks that all branches have the same normal list and total crossing weight, and bounds their maximum length. It repeats the check for both composites with the formal inverse, requiring the empty normal list and weight zero.

The starting width is part of the data. We enumerate histories of at most four events with widths one through four at every frontier, including the terminal one. There is no width cutoff during reduction. The~$340\,476$ inputs give the following counts of overlapping steps in the initial lists, counted by position.
\[
 \begin{array}{c|rrrr}
 \text{pair of rules}& SS&CC&SC&CS\\ \hline
 \text{occurrences}&5\,576&1\,976&7\,288&7\,288 .
 \end{array}
\]
For an independent count, let~$T_{ij}$ be the number of single events taking width~$i$ to width~$j$ within the cutoff. There are two signs and~$i-m+1$ positions for an input of width~$m$. Thus
\[
 T=\begin{pmatrix}
 2&2&0&0\\
 2&6&4&0\\
 0&4&10&6\\
 0&0&6&14
 \end{pmatrix},
 \qquad
 \bigl(\mathbf 1^{\mathsf T}T^r\mathbf 1\bigr)_{r=0}^4
 =(4,56,960,17\,408,322\,048),
\]
where~$\mathbf 1$ is the column of four ones. The sum recovers the number of starting histories.

Separately the script constructs the sharp schedules for all~$N\le8$ and each feasible~$d$. It checks the group cochains of Section~\ref{examples} and the cocycle equation for~\eqref{mixed-form} over the~$32$ flat edge labellings of a 5-simplex, using the ten basis choices of~$a_{0ij}$ for each. On both lifts it checks the primitive~$D\smile a$ face by face. These computations test the formulas in concrete models. The proofs above are independent of them.

\clearpage
\newcommand{\doiurl}[1]{\mbox{\href{https://doi.org/#1}{\textsc{doi}: \nolinkurl{#1}}}}
\newcommand{\arxivurl}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv: \nolinkurl{#1}}}}

\end{document}